\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Sharp lattice local expansions for critical elephant walks with median and nonuniform recall}
\author{Zackary Loevseth}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider the walk started at a fair sign, whose next increment copies the sign at the median of three independently and uniformly sampled past indices with probability $13/16$, reversing otherwise. We prove a uniform lattice local central limit theorem under exact standardization, with variance $(225/64)n\log n+O(n)$ and a strictly positive limiting constant for the standardized supremum error multiplied by $(\log n)^2$. The proof gives all fixed orders of local expansion for polynomial sampling densities at their critical copying probabilities. Under the positive critical array hypotheses and deterministic estimates of Wang and Yang, the expansion extends to arbitrary divergent variance clocks, and a corresponding local density expansion holds for summable clocks. The Fourier proof uses independent-root smoothing, Gaussian replacement of late innovations, and summable characteristic-function corrections. A fourth-cumulant sign bound gives sharpness. The known uniform-recall critical correction and rate are credited explicitly; finite diagnostics corroborate but do not prove the asymptotic statements.
\end{abstract}
\paragraph{Prior context.}
Wang and Yang~\cite[Example 7]{wy} identify the critical median rule and the beta sampling density, and give weak functional limits under their assumptions. The local question here is derived, not a conjecture said to be posed in that source. For fair uniform recall at criticality, Murahara and Tokumitsu~\cite[Theorems 1.1, 1.3, (1.5)--(1.6), and display after (7.19)]{mt} already prove the fourth-cumulant local correction with uniform $O(H_n^{-3})$ remainder under exact standardization, where $H_n=\sum_{j\le n}1/j$. They obtain the sharp leading supremum constant $(9+\pi^2/2)/(8\sqrt{2\pi})$ when the local error is multiplied by $(\log n)^2$. Their Lemma 4.1 inspires the independent-forest concentration argument. We do not assert novelty for the uniform leading rate or correction. The analytic polynomial proof below is self-contained apart from standard analysis and probability; the wider array extension uses Wang and Yang's deterministic estimates with the precise exponent convention below.
\section{Results and scope}\label{results-and-scope}

Start with a fair sign. Given the earlier signs let the conditional mean of \(X_j\in\{-1,1\}\) be \(m_j=\sum_{k<j}C_{jk}X_k\), with deterministic nonnegative rows of mass at most \(\theta<1\). Write \[
 S_n=\sum_{j\le n}X_j,\quad s_n^2=E S_n^2,\quad
 y_j=E[X_jX_1],\quad B_n=\sum_{j\le n} y_j,\quad
 V_n=s_n^2/B_n^2,\quad T_n=\sum_{j\le n} B_j^{-2}.
\] The law is sign symmetric. All local assertions are uniform over integers \(k\equiv n\bmod 2\), including those outside the support. The error constants may depend on the fixed law and the fixed expansion order; the standard deviation \(s_n\) and normalized variance \(V_n\) are exact, not asymptotic substitutes. Write \(\phi\) for the standard normal density.

First take any polynomial probability density \(f\) on \([0,1]\). Recall \(\lceil(j-1)U\rceil\) with independent \(U\) of density \(f\) and copy with probability \((1+a)/2\), reversing otherwise. Thus \(C_{jk}\) is \(a\) times the mass of cell \(k\) in the partition into \(j-1\) equal cells. Set \[
 M(z)=\int_0^1x^{z-1}f(x)\,dx,\qquad a=1/M(1/2),\qquad
 C_*=\frac{2}{-aM'(1/2)} .
\] Then \(B_n\sim b\sqrt n\) for some \(b>0\), \(s_n^2=C_*^2 n\log n+O(n)\), and the following expansion holds for every fixed integer \(R\ge2\), with \(x=k/s_n\): \[
 \frac{s_n}{2}P(S_n=k)=\phi(x)+
 \sum_{\ell=2}^R c_{2\ell} V_n^{-\ell}\phi^{(2\ell)}(x)+O_R(V_n^{-R-1}). \tag{1}
\] The coefficients are constants given by convergent series below, with \(c_4\le-1/12\). In particular \[
 V_n^2\sup_k\left|\frac{s_n}{2}P(S_n=k)-\phi(k/s_n)\right|
 \longrightarrow 3\phi(0)|c_4|. \tag{2}
\]

The median of three independent uniform indices is obtained by rounding the median of three independent continuous uniforms, since rounding is nondecreasing. Thus \(f(x)=6x(1-x)\), \(M(z)=6/((z+1)(z+2))\), \(a=5/8\), copying probability \(13/16\), and \(C_*=15/8\). This yields the median-recall local limit in the derived question, with \(s_n^2=(225/64)n\log n+O(n)\). If \(E_n\) is the supremum error in (2) before multiplication by \(V_n^2\), then \((\log n)^2E_n\to 3\phi(0)|c_4|(8b/15)^4>0\). In particular the error order is sharply \((\log n)^{-2}\). The median is a rank of sampled indices, not the majority of their signs. The polynomial family includes every fixed order statistic with replacement.

More generally take the positive critical arrays of {[}WY, Theorem 2.4{]}, with fair initialization. Explicitly, \(C_{jk}=a\sum_h w_{jh}P^{(h)}_{jk}\) for finitely many probability kernels on earlier indices, nonnegative weights with Cesàro means \(w_h\) summing to one, and row masses bounded away from zero and one. For each kernel the histograms \(g_n(x)=nP^{(h)}_{n+1,\lceil nx\rceil}\) have bounded \(L^{p_0}\) norms and bounded \(L^{r_0}(0,c)\) norms for some \(1<p_0<2<r_0<\infty\), \(0<c<1\). Right multiplication by each kernel is bounded on row \(\ell^{r_0}\), and \(\|g_n-f_h\|_1\) tends to zero in Cesàro mean for a probability density \(f_h\). The Cesàro assumption is on the individual \(L^1\) errors of each component. Use common exponents and \(c\) as in {[}WY{]}; no convergence of individual row masses or pointwise moment balance is required. Define \(M,a,C_*\) as above for \(f=\sum_h w_h f_h\).

\begin{itemize}
\tightlist
\item
  If \(T_n\to\infty\), (1) and (2) hold with \(V_n\sim C_*^2 T_n\).
\item
  If \(T_\infty<\infty\), \(S_n/B_n\) converges in law to a variable with smooth density \(p\) having bounded derivatives of every order. Set \(V_\infty=\lim V_n\) and \(\Delta_n=V_\infty-V_n\sim C_*^2(T_\infty-T_n)\). For each fixed integer \(R\ge0\), with \(x=k/B_n\), \[
   \frac{B_n}{2}P(S_n=k)=
   \sum_{\ell=0}^R \frac{(-\Delta_n/2)^\ell}{\ell!}p^{(2\ell)}(x)
   +O_R(\Delta_n^{R+1}). \tag{3}
  \] These are two cases of the same critical local expansion argument.
\end{itemize}

\section{Coefficients}\label{coefficients}

Let \(m_1=0\), \(D_j=X_j-m_j\), \(v_j=E D_j^2=1-E m_j^2\ge1-\theta^2\). The \(D_j\) are martingale differences for the natural filtration \(\mathcal F_j\), with unconditional variances \(v_j\). Triangular substitution gives \[
 S_n=\sum_{j\le n} W_{n,j} D_j,\qquad
 W_{n,k}=1+\sum_{j=k+1}^n C_{jk} W_{n,j},\qquad
 W_{n,1}=B_n.
\] The last identity follows by taking the inner product with \(X_1\). Put \(A_{nj}=W_{n,j}/B_n\) for \(j\le n\) and zero otherwise. Then \(V_n=\sum_j v_j A_{nj}^2\).

In both models \(\|m_j\|_2=O(j^{-\delta})\) for some \(\delta>0\). Indeed take \(p=p_0\) in the array case and any fixed \(1<p<2\) for a polynomial density. The uniform histogram \(L^p\) bound gives \(\max_k C_{jk}=O(j^{-(1-1/p)})\) by Hölder. Also \(\sup_{j\ge2}\sum_k C_{jk}(j/k)^\delta<1\) for sufficiently small positive \(\delta\), since \(j/k\le2/x\) on cell \(k\) and \(\|(2/x)^\delta-1\|_{p/(p-1)}\to0\). Choose \(\delta<(1-1/p)/2\). Replacing \(X_k\) by \(D_k+m_k\) in \(m_j\) gives \[
 \|m_j\|_2\le O(j^{-(1-1/p)/2})+\sum_k C_{jk}\|m_k\|_2
\] by orthogonality. Induction after multiplying by \(j^\delta\) proves the bound.

Here are the deterministic estimates used below. Let \(L_m=m/B_m^2\), and take blocks \(I_m=[m,2m)\cap\mathbb N\). We have \(B_n\) regularly varying of index \(1/2\), hence \(L_m\) slowly varying. There exist limits \(h_j=\lim_n A_{nj}\) with \(h_1=1\), and some \(\eta,\lambda>0\) such that for \(1\le m\le n\) \[
 \sum_{I_m}(A_{nj}^2+h_j^2)\lesssim L_m,\qquad
 \sum_{I_m}(A_{nj}-h_j)^2\lesssim L_m(m/n)^{2\eta},\qquad
 |A_{nj}|+|h_j|\lesssim j^{-\lambda}. \tag{4}
\] Also \[
 \frac1m\sum_{I_m}(B_jh_j-C_*)^2\longrightarrow0. \tag{5}
\]

For the general arrays, {[}WY, Theorem 2.4, (4.27), Lemma 4.10, (4.43), Proposition 4.11, (4.48) and (4.52){]} give these directly as follows. In their notation \(y_j A_{nj}=v_{n,j}\), \(y_j h_j=v_j^{\rm WY}\) and \(j y_j\asymp B_j\). Thus (4.43) gives the second block estimate. The first follows from (4.48). The source uses the exponents with a different convention: write \(r_0\) for our common exponent, and choose \(2<s<r_0\). Wang--Yang (pp.~5, 38) denote \(s\) by \(r\) and reserve \(r'=r/(r-1)<2\) for its conjugate. By (4.52), p.~47, \[
 \sup_{m,n}\frac1m\sum_{j\in I_m}|B_j A_{nj}|^s<\infty.
\] Pass to the coordinatewise limit on each fixed block for \(h\). With \(m=j\), keeping one term yields \(|A_{nj}|+|h_j|\lesssim j^{1/s}/B_j=O(j^{-\lambda})\) for any \(0<\lambda<1/2-1/s\) by regular variation. The text directly following (4.52) gives (5) for \(h\). Thus no pointwise asymptotic of \(B_j h_j\) is assumed.

\subsection{Independent derivation for polynomials}\label{independent-derivation-for-polynomials}

Write \(f(x)=\sum_{r=0}^d c_r x^r\). Only in this paragraph and the matrix computation \(c_r\) denotes a polynomial coefficient. At fixed \(n\) let \[
 H_{r,k}=k^r\sum_{j=k+1}^n\frac{W_{n,j}}{(j-1)^{r+1}},\quad
 z_k=(1,(H_{r,k})_{r=0}^d)^t,\qquad
 \ell_k=\left(1,\left(a c_r\frac{k^{r+1}-(k-1)^{r+1}}{(r+1)k^r}\right)_r\right).
\] By cell integration \(W_{n,k}=\ell_k z_k\). For \(k\ge2\), \(H_{r,k-1}=(1-1/k)^r H_{r,k}+W_{n,k}/(k-1)\). Thus \(z_n=e=(1,0,\ldots,0)^t\) and \(z_{k-1}=M_k z_k\), where, with \(d_0=(a c_r)_r\) a column and \(\mathbf1\) a column of ones, \[
 M_k=I+F/k+O(k^{-2}),\qquad
 F=\begin{pmatrix}0&0\\ \mathbf1&\mathbf1 d_0^t-\operatorname{diag}(r)\end{pmatrix},
 \qquad \ell_k=\ell+O(1/k),\quad \ell=(1,d_0^t).
\] For \(\Re z>0\), the determinant lemma gives \(\det(zI-F)=z\prod_r(z+r)(1-aM(z))\). The root \(1/2\) is simple and strictly dominant in real part, since \(M\) decreases strictly on the positive real axis and the integral triangle inequality is strict at nonreal arguments. With \(P\) the spectral projection at \(1/2\), solving the block system gives \(\ell(zI-F)^{-1}e=1/[z(1-aM(z))]\) away from the roots. The residue yields \(\ell P e=C_*\).

Put \(N_j=\sqrt{(j-1)/j}M_j\), \(E_j=\exp((F-I/2)\log(j/(j-1)))\), and \(R_j=N_j-E_j=O(j^{-2})\). Use \(N_{k,n}=N_{k+1}\cdots N_n\) and similarly for \(E\). Jordan form gives \(E_{k,n}=P+O((k/n)^\eta)\) for some \(0<\eta<1/2\). Telescope \[
 N_{k,n}=E_{k,n}+\sum_{j=k+1}^n N_{k,j-1}R_j E_{j,n}.
\] Taking norms and iterating bounds the product by \(C\prod_{j>k}(1+C/j^2)\). It follows that \(N_{k,n}=Q_k+O((k/n)^\eta)\), where \(Q_k=P+\sum_{j>k}N_{k,j-1}R_j P=P+O(1/k)\). Indeed the error sum is bounded by \(C/n+C\sum_{j>k}^n j^{-2}(j/n)^\eta\). Consequently \[
 W_{n,k}/\sqrt n=d_k+O(k^{-1/2}(k/n)^\eta),\qquad
 d_k=\ell_k Q_k e/\sqrt k=(C_*+O(1/k))/\sqrt k .
\] Every \(d_k\) is positive, since for fixed sufficiently large \(j>k\), \(W_{n,k}\ge C_{jk}W_{n,j}\) and every cell has positive mass. Thus \(b=d_1\), \(h_k=d_k/b\), proving (4)--(5). Squaring the displayed estimate and using \(1-v_k=O(k^{-2\delta})\) gives \(s_n^2/n=C_*^2\log n+O(1)\), as \(\sum_{k\le n}k^{-1}(k/n)^\eta=O(1)\).

\section{Variance and Fourier smoothing}\label{variance-and-fourier-smoothing}

Write \(Y_j=\sum_{i\le j}h_i D_i\), \(U_j=E Y_j^2\), and \(Y_0=U_0=0\). By (5), comparability of \(B_i\) on each block, Cauchy--Schwarz and \(v_i\to1\), \[
 \sum_{i\in I_j} v_i h_i^2\sim C_*^2\sum_{i\in I_j}B_i^{-2}\asymp L_j .
\] By (4), \(|V_n-U_n|\lesssim\sum_{m=1,2,4,\ldots\le n} L_m(m/n)^\eta=O(L_n)\), using the Potter bound for slow variation. The same argument through \(M=\lfloor\sqrt n\rfloor\) gives \[
 \sum_{j\le M}(A_{nj}-h_j)^2+
 \left|\sum_{j\le M}v_j A_{nj}^2-U_M\right|=O(n^{-\gamma}) \tag{6}
\] for some \(\gamma>0\), since \(L_m=O_\epsilon(m^\epsilon)\) for every \(\epsilon>0\). Likewise \(U_n,V_n,T_n=O_\epsilon(n^\epsilon)\).

Each fixed number of adjacent dyadic blocks just below or above \(n\) contributes asymptotically that number times \((\log 2)L_n\) to the corresponding sum of \(B_j^{-2}\), by uniform regular variation. Thus \(L_n=o(T_n)\), and in the summable case \(L_n=o(T_\infty-T_n)\). Summing the block equivalence from 1 through \(n\) (the last partial block is \(O(L_n)\)), or from \(n+1\) to infinity, proves the stated variance equivalents. In particular in the finite case \(V_\infty=U_\infty\) and \(\Delta_n>0\) eventually. In the divergent case \(V_n\) grows more slowly than every positive power of \(n\). In the finite case \(\Delta_n\) decays more slowly than every negative power.

Let \(g_n(t)=E e^{itS_n/B_n}\) on \(|t|\le\pi B_n/2\), extended by zero elsewhere. Put \[
 G_n(t)=E e^{itY_M}\exp(-(V_n-U_M)t^2/2).
\] For sufficiently large \(n\) the Gaussian variance in this formula is positive. We show that for every fixed nonnegative integer \(q\) and some \(\gamma_q>0\), \[
 \int_{\mathbb R}(1+|t|^q)|g_n(t)-G_n(t)|\,dt=O(n^{-\gamma_q}). \tag{7}
\] First, \(V_n-U_M=\sum_{M<j\le n}v_jA_{nj}^2+O(n^{-\gamma})\ge c n/B_n^2-O(n^{-\gamma})\) by (6), \(W_{n,j}\ge1\) and \(v_j\ge1-\theta^2\), using the last half of the row. Hence it is at least \(c_\epsilon n^{-\epsilon}\) for every \(\epsilon>0\) for large \(n\).

For the high frequencies fix the horizon \(n\) and use an independent forest on \(\{1,\ldots,n\}\). At \(j\) attach to \(k\) with probability \(C_{jk}\), otherwise start a root. Each root carries an independent fair sign inherited by its descendants. This gives the prescribed conditional means and thus the same law. Let \(a_i=\sum_{i<j\le n}C_{ji}\) and \(N_n\) count isolated roots. The finite forest satisfies \[
 P(i\text{ is an isolated root})=\Big(1-\sum_{k<i}C_{ik}\Big)\prod_{i<j\le n}(1-C_{ji})
 \ge (1-\theta)e^{-a_i/(1-\theta)}.
\] The inequality uses \(\log(1-u)\ge -u/(1-\theta)\) on \([0,\theta]\). Since \(\sum_i a_i\le(n-1)\theta\), Jensen gives \(E N_n\ge n(1-\theta)e^{-\theta/(1-\theta)}=cn\). Changing one attachment affects at most three isolation indicators, so bounded differences give probability at most \(e^{-c'n}\) of fewer than \(cn/2\) isolated roots. Conditioning on the forest, each isolated root gives a cosine factor. Thus on the central interval \[
 |g_n(t)|\le e^{-c''nt^2/B_n^2}+e^{-c'n}.
\] This adapts the tree smoothing of {[}MT, Lemma 4.1{]}. The integrals of both \(|g_n|\) and \(|G_n|\) with any fixed polynomial weight beyond \(|t|=n^\alpha\) decay faster than every inverse power for every fixed \(\alpha>0\), since \(B_n=n^{1/2+o(1)}\).

For the remaining frequencies, replace the terms \(A_{nj}D_j\), \(j>M\), in reverse order by independent centered Gaussians of variances \(A_{nj}^2v_j\). For any real coefficient \(d\), Taylor expansion through degree two, conditioning on the past, bounds one characteristic-function error in mean absolute value by \[
 C\left(t^2 d^2 E m_j^2+|t|^3 |d|^3\right), \tag{8}
\] since \(E(D_j^2\mid\mathcal F_{j-1})-v_j=E m_j^2-m_j^2\) and third absolute moments are bounded. The already replaced later factors have modulus at most one. By (4) and the bound on \(m_j\), the sum over \(j>M\) is \(O(n^{-\gamma'}(t^2+|t|^3))\) for some \(\gamma'>0\), using \(\sum A_{nj}^2=O_\epsilon(n^\epsilon)\). By (6) and orthogonality the prefix and remaining Gaussian variance can be changed to those in \(G_n\) at cost \(O(n^{-\gamma/2}(|t|+t^2))\). Integrating for sufficiently small \(\alpha>0\) proves (7).

\section{Summable local errors}\label{summable-local-errors}

For real \(t\) define \[
 r_j(t)=E e^{itY_j}-E e^{itY_{j-1}} e^{-v_jh_j^2 t^2/2},
 \qquad e_j=h_j^2\|m_j\|_2+|h_j|^3 .
\] For some \(\sigma>0\), \(\sum j^\sigma e_j<\infty\) by (4), the bound on \(m_j\) and summation over dyadic blocks. Each \(r_j\) is real and even, with derivatives of orders 0 through 3 vanishing at zero. For every fixed integer \(d\ge0\) and \(\epsilon>0\), \[
 |r_j^{(d)}(t)|\le C_{d,\epsilon}j^\epsilon e_j(1+|t|)^3. \tag{9}
\] Indeed write the conditional difference for the increment versus a Gaussian of variance \(v_j\), multiplied by \(e^{itY_{j-1}}\). For a variable \(Z\) equal to \(D_j\) or that Gaussian, expand \(e^{ith_j Z}\) through second order. For \(b=0,1,2\) time derivatives, the differentiated remainder is bounded by \(C |h_j Z|^3 |t|^{3-b}\) by Taylor's formula. For \(b\ge3\) bound the derivative by \(|h_j Z|^b\), using bounded \(h_j\) and uniformly bounded conditional moments. The surviving quadratic difference costs \(C h_j^2(1+|t|)^2|m_j^2-E m_j^2|\). When derivatives hit the prefix use Cauchy--Schwarz, \(\|m_j^2-E m_j^2\|_2\le 2\|m_j\|_2\) and \(E|Y_{j-1}|^b=O_{b,\epsilon}(j^\epsilon)\). The latter follows by iterating conditional Hoeffding bounds with variance proxy \(\sum_{i<j} h_i^2\lesssim U_{j-1}\). This proves (9).

Telescoping gives \[
 G_n(t)=e^{-V_n t^2/2}
   +\sum_{j\le M} r_j(t)e^{-(V_n-U_j)t^2/2}. \tag{10}
\] For every \(\epsilon>0\), uniformly in \(j\le M\) for large \(n\), \[
 V_n-U_j\ge c_\epsilon j^{-\epsilon}. \tag{11}
\] For \(2j\le M\) use \(U_{2j}-U_j\) and the block estimate of Section 3 for large \(j\). Removing its first term costs \(v_j h_j^2=O(j^{-2\lambda})=o(L_j)\). Finitely many small \(j\) are covered by a later fixed positive block. For \(j>M/2\) use \(V_n-U_M\gtrsim n/B_n^2\) and \(j\asymp\sqrt n\). In the summable case the same bound holds for \(U_\infty-U_j\) for every \(j\) by the block argument.

In particular, for each fixed \(q\ge0\) the weighted absolute integral with weight \(1+|t|^q\) of the \(j\)th summand in (10) is at most \(C_q e_j j^{\sigma/2}\). Indeed apply (9) and integrate the Gaussian in (11), choosing \(\epsilon\) sufficiently small. This also bounds the corresponding infinite-limit summand with \(U_\infty\) in place of \(V_n\) when finite. Hence these integrals summed over \(j>J\) are \(O_q(J^{-\sigma/2})\), and the weighted absolute integrals of \(G_n\) are uniformly bounded.

\section{Divergent clock}\label{divergent-clock}

For fixed \(\ell\ge2\) define \[
 b_{j,2\ell}=\frac{(-1)^\ell}{(2\ell)!}
 \left.\frac{d^{2\ell}}{dt^{2\ell}}\left(e^{U_jt^2/2}r_j(t)\right)\right|_{t=0},
 \qquad c_{2\ell}=\sum_{j\ge1} b_{j,2\ell}.
\] By (9) and subpower growth of \(U_j\) the series converge absolutely with tails \(O_\ell(J^{-\sigma/2})\).

Set \(V=V_n\). For terms of (10) with \(U_j\le V/2\), expand \(e^{U_jt^2/2}r_j(t)\) through degree \(2R+1\), keeping the factor \(e^{-Vt^2/2}\) outside. The polynomial is \(\sum_{\ell=2}^R b_{j,2\ell}(it)^{2\ell}\). By (9), Leibniz' rule and Taylor's theorem the error after restoring the factor is at most \[
 C_R e_j j^{\sigma/2}|t|^{2R+2}(1+|t|)^{2R+5}e^{-Vt^2/4}.
\] Here every fixed power of \(1+U_j\) is absorbed by an arbitrarily small power of \(j\). The summed error in \(L^1(dt)\) is \(O_R(V^{-R-3/2})\). For any fixed \(D>0\), all \(j\) with \(U_j>V/2\) satisfy \(j>V^D\) eventually by subpower growth. Also \(M>V^D\) eventually. Thus by Section 4 the omitted summands and the errors in extending the coefficient sums to infinity cost less than any fixed inverse power of \(V\) in \(L^1\), choosing \(D\) sufficiently large. The same holds for (7). This yields \[
 \left\|g_n-e^{-Vt^2/2}\left(1+\sum_{\ell=2}^R c_{2\ell}(it)^{2\ell}\right)\right\|_1
 =O_R(V^{-R-3/2}).
\] For allowed \(k\), Fourier inversion on the span-two lattice gives \[
 \frac{B_n}{2}P(S_n=k)=\frac1{2\pi}\int_{\mathbb R} e^{-itk/B_n}g_n(t)\,dt.
\] Multiplying by \(\sqrt V\) and changing variables proves (1).

To see that the correction cannot vanish, telescoping through \(m\) gives \(1+\sum_{j\le m}e^{U_jt^2/2}r_j(t)=e^{U_m t^2/2} E e^{itY_m}\). Hence \(24c_4=\lim_m(EY_m^4-3U_m^2)\). For any four indices, \[
 \operatorname{cum}(X_i,X_j,X_k,X_l)\le -2 y_i y_j y_k y_l .
\] First \(E X_iX_j\ge y_i y_j\) by expanding a unique latest index by its conditional mean until the two indices coincide, using \(y_j=\sum_{k<j} C_{jk} y_k\) for \(j>1\). For the fourth joint cumulant (fourth product moment minus the three pair products), a unique latest index may likewise be replaced by its linear conditional mean in every term. This reduces the largest index and preserves the desired inequality by nonnegativity. If the latest appears at least twice, say \(l=k\), the cumulant is exactly \(-2 E(X_iX_k) E(X_jX_k)\) since \(X_k^2=1\). This proves the claim, including all ties.

For \(n\ge m\), \(E(S_n/B_n\mid\mathcal F_m)\) is a nonnegative linear combination of \(X_1,\ldots,X_m\) by iterated substitution. Its inner product with \(X_1\) is one. Multilinearity therefore bounds its fourth cumulant by \(-2\). It equals \(\sum_{j\le m}A_{nj}D_j\), tending in every moment to \(Y_m\) as \(n\to\infty\) for fixed \(m\). Thus \(c_4\le-1/12\). Fourier inversion bounds \(|\phi^{(4)}(x)|\) by \(\phi^{(4)}(0)=3\phi(0)\), and allowed lattice points approach zero after standardization. Equation (1) with \(R=2\) now gives (2).

\section{Summable clock at criticality}\label{summable-clock-at-criticality}

Here \(Y_m\to Y_\infty\) in \(L^2\) by orthogonality. Also \(S_n/B_n\to Y_\infty\) in \(L^2\) since (6) controls the prefix and \(V_n-U_M\to0\). The characteristic function \(g_\infty\) of \(Y_\infty\) is given by (10) with \(V_n\) replaced by \(U_\infty\) and the sum extended to infinity, by telescoping and taking limits. Section 4 gives integrability with every polynomial weight, hence the asserted smooth bounded density and derivatives.

For all large \(n\), \(\Delta_n>0\). In (10) multiplying by \(e^{-\Delta_n t^2/2}\) gives exactly the first \(M\) terms and base Gaussian of the infinite series. Thus \[
 \int(1+|t|^q)|g_\infty(t)-e^{-\Delta_n t^2/2}G_n(t)|\,dt=O_q(M^{-\sigma/2}).
\] Put \(w=\Delta_n t^2/2\), \(P_R(w)=\sum_{\ell=0}^R w^\ell/\ell!\). Multiply this estimate by the polynomial in the sense of taking \(q=2R\) and using \(\Delta_n\le1\) eventually. Since \(0\le1-e^{-w}P_R(w)\le w^{R+1}/(R+1)!\) and \(G_n\) has bounded weighted absolute integrals, (7) gives \(\|g_n-P_R(w)g_\infty\|_1=O_R(\Delta_n^{R+1})\). Polynomially small errors in \(n\) are absorbed because \(\Delta_n\) decays more slowly than any negative power. Lattice inversion gives (3). This concludes the proof.

\section{Finite evidence and limitations}
The original archived calculations use two exact approaches: enumeration of sign paths and a subset/Walsh recursion. They agree exactly in 40 cases on the model and horizon, response coefficients, variance, fourth cumulant and probability mass function. These finite checks do not constitute the proof of the local limit.
 
The separate automated review counted ordered triples of sampled indices and enumerated the fair median sign law through $n=20$; its independent forward recursion for mixed moments of $\sum X_i$, $\sum iX_i$, $\sum i^2X_i$ agrees on the overlap and reaches $n=2^{20}$. At that finite horizon the reported values are $B_n/\sqrt n=1.65108$, $V_n=14.7906$, and $\kappa_4(S_n)/(24 B_n^4)=-0.904743$. These are finite numerical diagnostics, not estimates asserted as limiting constants. The reviewer also checked exact uniform PMFs and moments through 512 and floating-point probabilities through 16,384. The admissible-array examples include coefficients that vanish on infinitely many indices, while others grow relative to $1/B_j$ on a sparse subsequence; thus the mean-square block condition is essential rather than a pointwise equivalent. The archived stress tests also include a summable-clock case and a divergent double-logarithmic clock. The proposed general-array error is $V_n^{-2}$, not universally $(\log n)^{-2}$.
 
The amended independent review corrects the finite-forest horizon and above-two block exponent notation and expands prior uniform attribution. Those corrections are incorporated in this manuscript. It also records distinct reviewer-origin extensions of the fourth-cumulant bound and boundary examples for weaker operator hypotheses; those are retained as separate evidence and not promoted to additional theorems in this draft. In particular, a row operator bound only at exponent two does not fall within the stated hypotheses. The finite-clock statement uses its eventual positive variance difference and smooth density; it does not require matching a possibly negative variance difference at small horizons.
 
The original archived offline runner requires Python 3.10+ and cmp. The independent package contains scripts and reproduction instructions requiring Python 3, NumPy and a C++17 compiler. Both archives are retained privately and include exact input and output records; finite computations illustrate the analytic identities. These finite calculations are not a proof-assistant certification of the analytic results.
 
The historical source screens checked versioned Wang--Yang and Murahara--Tokumitsu and related classical superdiffusive work, but remain incomplete due to indexing limitations, API failures and restricted repository searches. No priority or resolution of an expressly posed open problem is asserted. I designed the AI orchestration, including the instructions and verification steps used throughout the research. The proof involves AI-assisted mathematical development, exact computational checks and independent automated adversarial review. No human peer review or formal certification is claimed.

\end{document}